\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,xcolor,needspace}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{164568}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Which Causal Models Give the Same Choices?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\X}{\mathcal X}
\newcommand{\HH}{\mathcal H}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathsf I}
\newcommand{\dd}{d_{\HH}}
\newcommand{\gain}{\mathcal G}
\newcommand{\sg}{\operatorname{sig}}
\newcommand{\reach}{\rightsquigarrow}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt,leftmargin=*}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\title{\vspace{-2.7em}Which Causal Models Give the Same Choices?}
\author{Ryan Saklad}
\date{December 2026\vspace{-0.9em}}
\begin{document}
\maketitle

\begin{abstract}
An agent chooses whether to act after local interventions on a finite acyclic system.
Which of its conditional probabilities can be inferred from all its choices?
We characterize the entire set of compatible models, allowing the causal graph
to vary. For a fixed gain that can have either sign at every observation,
two models admit the same optimal policy on all mixtures of local maps exactly
when one can change their tables one at a time, each change confined to situations
where its variable can no longer affect a relevant mean. Influence is positive
exactly when, at some state extending the situation, a path of acting arrows
leads from the variable to a coordinate that can change a readout at that
same state. For each model this test determines the unique least set of
extra coordinates whose marginal laws suffice for full identification.
If the interventional means differ by at most $\eta$, the changes can be
ordered so that each row's move in total variation times its current
influence is at most $2\eta$. The factor two is sharp even for two bits.
We derive corresponding guarantees for bounded regret, unknown gains and
binary logit choices.
\end{abstract}

\section{A decision that hides a causal arrow}

A system needs two keys to start. Trying to start it pays $2$ when both
keys work and costs $1$ otherwise. Suppose an operator can force either
key to work, disable it, or reverse the bit it would have produced.
Repeated trials under all these manipulations might seem enough to tell
whether the first key affects the second.

\begin{example}[Two keys]\label{ex:keys}
The operator sees neither bit before deciding. Write $X,Y$ for the two
bits after any manipulation. In the first model a fair $X$ influences
$Y$. The second uses two independent fair bits. In the third a fair $Y$
influences $X$. Their original probability tables are
\[
\begin{array}{c@{\qquad}c@{\qquad}cc}
\toprule
\text{model}&\text{first draw}&
 P(\text{second}=1\mid\text{first}=0)&
 P(\text{second}=1\mid\text{first}=1)\\
\midrule
A:\ X\to Y & X & 9/10 & 1/2\\
B:\ X,\ Y  & X & 1/2  & 1/2\\
C:\ Y\to X & Y & 1/10 & 1/2\\
\bottomrule
\end{array}
\]

\noindent
Each table uses the \emph{manipulated} first bit. For maps $s_X,s_Y$ of
the bits, let $p_i$ be the probability that $s_i$ sends a fair bit to
$1$. In every model,
\[
 P(X=Y=1)=p_Xp_Y .
\]
Indeed, once the first bit is $1$, the second draw is fair. Thus the
mean gain is always $3p_Xp_Y-1$, even though the models disagree on
whether and in which direction one key affects the other. Equality
persists under every randomized choice of maps. Every table entry lies
in $[1/10,9/10]$ and both causal arrows have total-variation strength
$2/5$. This illustrates the negative answer to Question~4.1
of \cite{agenda} given by Sneiderman \cite{sneiderman} and extended
to three graphs by Novikov \cite{novikov}. Dividing the gain by two
puts it in $[-1,1]$ and preserves every optimal choice.
\end{example}

There is a useful way to move between the models. First change the
$9/10$ to $1/2$. This makes no difference to the decision since failure
of the first key already determines the payoff. Now the keys are
independent. We can change the law of $X$ when $Y=0$, producing model $C$.
Trying that second change first would create a cycle.
The order is part of the explanation.

We show that this account generalizes to every pair of indistinguishable
finite acyclic models. To test whether a row change is detectable,
look for an extension of the situation in which every arrow on a path
from the edited variable acts and the endpoint can change a readout.
To determine \emph{every} table, a shorter local test gives the least
set of extra coordinates to measure. For approximate data the same ordering controls
the error of every replacement. Even small errors can conceal a large
change if the variable has little influence on any measured quantity.

\paragraph{What is observed.}
The results concern a complete family of experiments. The agent knows
the distribution of interventions in each task, but learns the realized
intervention only through the displayed variables. Its action is terminal.
We first analyze the means returned by the experiments and then show how
choices recover these means. Extra measurements in the design result are
available to the experimenter. The agent's information need not change.

\paragraph{Origins.}
Building on causal decision models \cite{pearl,everitt21},
Richens and Everitt \cite[Theorems 1--2 and Appendix C]{re}
introduced the central identification problem, the use of mixtures of
local interventions and the inference of means from switching points.
Their generic result leaves room for exceptional models. The world-model
agenda of the Math for AI Safety initiative \cite{levine,agenda} asks
how to replace genericity by explicit assumptions, how shared regret
limits identification and how to describe the whole identified set.
Related analyses of these questions are discussed below where their
arguments enter. Our comparison allows
arbitrary finite alphabets and all acyclic competitors on the same
variables. It imposes no lower bound on table entries or on the
size of an edge.

\section{Experiments and the exact identified set}

\paragraph{Models.}
Let $J$ be a finite set of variables, $A_j$ a finite alphabet of size at
least two for each $j$, and $\X=\prod_{j\in J} A_j$. A model $M$ has one
probability row $M_j(\cdot\mid x)$ on $A_j$ for every $j$ and $x\in\X$.
Write $x^{i:a}$ for the state obtained by changing $x_i$ to $a$.
The arrow $i\to j$ \emph{acts at $x$} if
\[
 M_j(\cdot\mid x^{i:a})\ne M_j(\cdot\mid x)
 \quad\text{for some }a\in A_i.
\]
It belongs to the graph of $M$ if it acts somewhere. We require this
graph to be acyclic. Each row then depends only on the parents of $j$,
since changing any other coordinate leaves it fixed. Redundant parent
labels play no role. The rows are specified even on assignments that
have probability zero without intervention.

\paragraph{Local maps and readouts.}
Draw the variables in a topological order. At $j$, draw from $M_j$ using
the values already produced and pass the result through a deterministic
map $s_j:A_j\to A_j$. The output of the map is the value seen downstream.
For the profile $s=(s_j)_{j\in J}$ and a readout $h:\X\to\mathbb R$ this gives
\begin{equation}\label{eq:law}
 P_M^s(x)=\prod_{j\in J}\ \sum_{a:\,s_j(a)=x_j}M_j(a\mid x),
 \qquad
 \E_M^s h=\sum_x P_M^s(x)h(x).
\end{equation}
In particular a constant map sets a variable to a chosen value. We write
$\E_M^{s;\,U=u}$ for the mean when the maps on $U$ are replaced by constants
$u$, retaining $s$ elsewhere. For a finite nonempty family $\HH$ of
readouts put
\[
 \dd(M,N)=\max_{s,\,h\in\HH}|\E_M^s h-\E_N^s h|.
\]
Models are \emph{equivalent} if $\dd(M,N)=0$. Taking mixtures of
profiles preserves the same error bound by linearity.

These experiments are closely related to circuit learning. Angluin,
Aspnes, Chen and Wu \cite[Lemma 5.4]{acw} relate correct gates to
equivalent deterministic circuits. Angluin, Aspnes, Chen, Eisenstat and
Reyzin \cite[\S\S 2.5, 5.5 and 8]{acer} study probabilistic circuits,
define strong behavioral equivalence under function injections, and
analyze test paths. A nonconstant scalar readout here can itself be
encoded by adding a binary output with success probability
$(h(x)-\min h)/(\max h-\min h)$. Their Lemmas 13 and 15 concern gate
correctness and its consequences for output error. The inverse question
here starts from output differences and asks which rows in two possibly
different graphs can account for them.

\paragraph{Situations and influence.}
Write $j\reach_M k$ for a directed path of length zero or more.
Set
\[
 U_M(j)=\{i\in J:j\not\reach_M i\}.
\]
A \emph{situation} of $j$ is an assignment $u$ to $U_M(j)$. It fixes
all the parents of $j$, so the row $M_j(\cdot\mid u)$ is well defined.
We use $\I_M(j,u)$ for the largest effect on the chosen readouts of
setting $j$ to different values while holding the situation fixed,
\begin{equation}\label{eq:influence}
 \I_M(j,u)=\max_{s,\,h\in\HH,\,a,b\in A_j}
 \left|\E_M^{s;\,U_M(j)=u,\,j=a}h-
       \E_M^{s;\,U_M(j)=u,\,j=b}h\right|.
\end{equation}
When the argument is a full state $x$, use its restriction to $U_M(j)$.
An edit at $j$ replaces its table, leaving all other tables unchanged
and preserving acyclicity. The edit is \emph{silent} if it changes rows
only at states with $\I_M(j,x)=0$, evaluated \emph{before} the edit.
We allow a replacement to leave the whole table unchanged.

\begin{theorem}[Equivalence by single-table changes]\label{thm:edits}
Models $M,N$ are equivalent if and only if one can get from $M$ to $N$
by silent edits, visiting each variable once. In that case one can
replace the tables of $M$ by those of $N$ in \emph{any} order listing
effects before causes in $M$. Every intermediate model is acyclic and
equivalent to $M$.

In particular, $M$ is the only model with its experimental means if and
only if $\I_M(j,u)>0$ for every $j$ and every situation $u$.
\end{theorem}

\begin{corollary}[A reversal admits a third graph]\label{cor:reverse}
Suppose $i\ne k$, $i\reach_M k$ and $k\reach_N i$ for equivalent
models $M,N$. There is an equivalent model in which neither variable
reaches the other.
\end{corollary}

Sneiderman \cite{sneiderman} and the Seinari group \cite{ss34}
analyze the two-variable case in detail. The corollary applies to reachability in an
arbitrary finite graph. It allows the intermediate graph to leave a
restricted class, for example one insisting that two named vertices
must be comparable.

\subsection{Proof by replacing tables}

Call $U\subseteq J$ \emph{ancestral} in $M$ if it contains the parents
of all its members. For a fixed profile, the variables in $U$ can be
drawn first. Write $p_M^s(u)$ for their joint probability. Then
\begin{equation}\label{eq:cut}
 \E_M^s h=\sum_u p_M^s(u)\E_M^{s;\,U=u}h .
\end{equation}
Indeed, the $U$ factors in~\eqref{eq:law} involve only $x_U$, and
forcing $U=u$ replaces them by the indicator of $x_U=u$. The joint
probabilities sum to one by sequential sampling. The forced mean
remains defined when $p_M^s(u)=0$.

\begin{lemma}[Ancestral replacement]\label{lem:hybrid}
If $U$ is ancestral in $M$, let $K$ use the tables of $M$ on $U$ and
those of $N$ elsewhere. Then $K$ is acyclic and
$\dd(M,K)\le\dd(M,N)$.
\end{lemma}
\begin{proof}
No arrow enters $U$ from outside, so a cycle would occur entirely in
one of the two original graphs. In~\eqref{eq:cut}, $K$ has the same
weights as $M$ and the same forced means as $N$. Consequently
\[
 \E_K^s h-\E_M^s h
 =\sum_u p_M^s(u)\bigl(\E_N^{s;\,U=u}h-\E_M^{s;\,U=u}h\bigr).
\]
Every term in parentheses has absolute value at most $\dd(M,N)$.
\end{proof}

Write $\tv(p,q)=\frac12\sum_a|p(a)-q(a)|$.
The next argument uses the ability to remap a set of values to one
output and its complement to another. Two-partition functions also
play a central role in the strong equivalence test of Angluin et al.\
\cite[Lemmas 22--23 and Corollary 24]{acer}.

\begin{lemma}[One table]\label{lem:table}
Suppose $K,L$ differ only at $j$. For every situation $u$ of $j$,
\[
 \I_K(j,u)\,\tv\bigl(K_j(\cdot\mid u),L_j(\cdot\mid u)\bigr)
 \le \dd(K,L).
\]
A silent edit preserves every experimental mean.
\end{lemma}
\begin{proof}
Only arrows entering $j$ can change. A path from $j$ cannot use such
an arrow, so $U=U_K(j)=U_L(j)$. Both $U$ and $U\cup\{j\}$ are
ancestral in both models. For fixed $s,h$ write
\[
 F_u(b)=\E_K^{s;\,U=u,\,j=b}h=\E_L^{s;\,U=u,\,j=b}h,\qquad
 q_u(a)=L_j(a\mid u)-K_j(a\mid u).
\]
Drawing $U$ first and $j$ next gives
\begin{equation}\label{eq:change}
 \E_L^s h-\E_K^s h=\sum_u p_K^s(u)\sum_a q_u(a)F_u(s_j(a)).
\end{equation}
For a silent edit either $q_u=0$ or $F_u$ is constant, so every
inner sum vanishes.

For the bound, force the desired $u$, choose $h$ and downstream maps
attaining~\eqref{eq:influence}, and choose $b_+,b_-$ maximizing and
minimizing $F_u$. Send all $a$ with $q_u(a)>0$ to $b_+$ and all
remaining values to $b_-$. The positive part of $q_u$ sums to the
total variation. The resulting difference in~\eqref{eq:change} is
exactly the left side of the asserted bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edits}]
Silent edits preserve means by Lemma~\ref{lem:table}. For the converse,
take a reverse topological order of $M$ and replace tables in that
order. The unreplaced variables always form an ancestral set in $M$.
By Lemma~\ref{lem:hybrid}, every intermediate model has distance zero
from $M$ if $N$ does. Consecutive models therefore have distance zero
from one another. Lemma~\ref{lem:table} forces the row to remain
unchanged at every situation of positive influence.

If all influences in $M$ are positive, even the first nontrivial
silent change is impossible. Conversely, suppose $\I_M(j,u)=0$.
Change $M_j$ on all states extending $u$ to a fixed probability law
different from the current row, possible since $|A_j|\ge2$. The new
row can depend only on coordinates in $U_M(j)$. None can be reached
from $j$, so the new incoming arrows create no cycle. The resulting
distinct model has the same means.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reverse}]
On a chain of silent edits from $M$ to $N$, take the first step
$K\to L$ at which $i$ ceases to reach $k$. Let $j$ be the edited
variable. A path from $i$ to $k$ in $K$ must use an arrow entering $j$,
so $j$ still reaches $k$ in $L$. A path in $L$ from $k$ back to $i$
would either avoid all arrows entering $j$ and give a cycle in $K$,
or reach $j$ by a nonempty path and give a cycle in $L$. Thus $L$
has neither reachability relation.
\end{proof}

\section{Where to measure}

We say the readouts are \emph{sensitive to $j$ at $x$} if
$h(x^{j:a})\ne h(x)$ for some $a$ and $h\in\HH$.
An arrow may act at some states and fail to act at others. A path
whose arrows are individually present can therefore be useless.

\begin{theorem}[One state for the whole path]\label{thm:path}
We have $\I_M(j,u)>0$ if and only if some state $y$ extending $u$
admits a path
\[
 j=j_0\to j_1\to\cdots\to j_r
\]
on which every arrow acts at $y$ and the readouts are sensitive to
$j_r$ at $y$. The length $r$ may be zero.
\end{theorem}

\begin{proof}
First suppose such a state exists. Sensitivity at the endpoint gives
positive influence by setting all other variables to their values at
$y$. We propagate the conclusion backwards one arrow at a time.

Suppose $i\to k$ acts at $y$ and $\I_M(k,y)>0$. Keep a witnessing
readout and maps for $k$. They set $i$ and every other parent of $k$
to their values at $y$. They also set every variable in $U_M(i)$,
since $U_M(i)\subseteq U_M(k)$. Write $F(a,b)$ for the mean when we
now set $i=a$ and $k=b$. It varies with $b$ at $a=y_i$. If it varies
with $a$ for any fixed $b$, we have the required influence of $i$.
Otherwise write $F(b)$. Choose a value of $i$ that changes the row
of $k$ relative to $y_i$. Some symbol has different probabilities
in these two rows. Map that symbol to $b_1$ and all others to $b_2$
with $F(b_1)\ne F(b_2)$. The two means now differ by the probability
difference times $F(b_1)-F(b_2)$. This proves $\I_M(i,y)>0$.

Conversely, suppose setting $j=a$ or $j=b$ gives different means for
fixed maps on the other variables. We prove the stronger assertion
that a witnessing state can be chosen with $y_j=a$ and with every
other constant map respected. Induct on the number of nonconstant
maps outside the tested coordinate. With none, $h$ itself changes at
the completely specified state. Otherwise take the earliest remaining
nonconstant variable $\ell$ in a topological order. Its parents other
than $j$ are fixed.

If the means still differ upon fixing $\ell=c$ for some $c$, apply
induction to that experiment. Otherwise let $F(c)$ denote the common
mean obtained by fixing $\ell=c$. Let $p_a,p_b$ be its two rows when
$j=a,b$ respectively. By drawing $\ell$ after its fixed parents,
the original difference equals
\[
 \sum_{z\in A_\ell}\bigl(p_a(z)-p_b(z)\bigr)F(s_\ell(z)).
\]
Thus $p_a\ne p_b$ and $F$ takes distinct values at two symbols.
Set $j=a$ and use induction on the experiment testing $\ell$ at
these symbols. There is one fewer nonconstant map outside the tested
coordinate. The resulting state respects every original constant
and $j=a$. Since the other parents of $\ell$ are fixed, changing
$j$ to $b$ changes the row of $\ell$ at this very state. Prepend
$j\to\ell$ to the path. For a witness to~\eqref{eq:influence}, the
respected constants include $u$.
\end{proof}

\subsection{The least set of additional measurements}

Suppose we can supplement $\HH$ with the marginal law of each variable
in $S\subseteq J$ for every experiment. The readouts are then
\[
 \HH[S]=\HH\ \cup\
 \{x\mapsto\ind_{\{x_i=a\}}:i\in S,\ a\in A_i\}.
\]
No joint measurements are required. To decide which marginals to add,
call $j$ \emph{active at $y$} if either the readouts are sensitive to
$j$ there or some arrow out of $j$ acts there. Define two sets
\begin{align*}
 B_M(\HH)&=\{j:\text{some situation of $j$ has no extension at which
 $j$ is active}\},\\
 D(\HH)&=\{j:\text{for some fixed $x_{-j}$ every $h\in\HH$ is constant in $x_j$}\}.
\end{align*}
The first uses the candidate model. The second can be computed from
the readouts alone.

\begin{theorem}[Minimum measurements]\label{thm:measure}
\begin{enumerate}[label=(\alph*)]
 \item The means for $\HH$ uniquely determine $M$ if and only if
 every situation of every variable admits an extension at which the
 variable is active.
 \item The means for $\HH[S]$ uniquely determine $M$ among all acyclic
 models if and only if $B_M(\HH)\subseteq S$.
 \item These means uniquely determine every acyclic model if and only
 if $D(\HH)\subseteq S$.
\end{enumerate}
In particular both design problems have a unique least solution
under inclusion.
\end{theorem}

\begin{proof}
For (a), a path from Theorem~\ref{thm:path} either has length zero
and gives sensitivity or begins with an acting arrow. This proves
necessity by Theorem~\ref{thm:edits}.

For sufficiency, work backwards in a topological order. Suppose every
strict descendant of $j$ has positive influence in every situation.
In a given situation of $j$ choose an extension $y$ witnessing activity.
Direct sensitivity suffices. Otherwise take an acting arrow $j\to k$ at
$y$. The induction hypothesis gives $\I_M(k,y)>0$. The one-arrow
argument of Theorem~\ref{thm:path} gives $\I_M(j,y)>0$. This induction
also covers sinks, where direct sensitivity is the only possibility.
Theorem~\ref{thm:edits} now gives uniqueness.

For (b), a coordinate indicator for $i$ never changes when a different
coordinate varies. At every state, the indicator of the current value
of $i$ changes upon moving $i$ to a different symbol. Thus
$B_M(\HH[S])=B_M(\HH)\setminus S$, and (a) applies. In particular,
if a necessary measurement is missing, one can change the corresponding
row on the entire failed situation as in Theorem~\ref{thm:edits}.
The competitor has the same alphabets and readouts and is acyclic.
It may introduce new parents among the fixed variables.

For (c), $B_M(\HH)\subseteq D(\HH)$ for every $M$. Equality holds for
every edgeless model, since its situations fix all the other coordinates
and there are no acting arrows. Such a model exists, for example with
independent uniform coordinates. Part (b) proves both directions.
\end{proof}

In Example~\ref{ex:keys} the least sets for $A,B,C$ respectively are
$\{Y\}$, $\{X,Y\}$ and $\{X\}$. In $A$, the situation $X=0$
hides $Y$, whereas $X$ has just one situation and matters when $Y=1$.
Thus an auditor checking $A$ can measure $Y$ alone. An auditor who
wants to identify any model of the two keys must measure both variables.

Measurement of sinks is a familiar theme in network identification.
Hendrickx, Gevers and Bazanella \cite[Theorem 4.3]{hgb} give a
criterion for linear dynamical trees. Vizuete and Hendrickx
\cite[Theorem 1]{vh} give a sink criterion for fully excited acyclic
networks in a class of nonlinear additive dynamics. Here even a
variable with children can need measurement because all its outgoing
arrows may fail in some situation. Conversely, an existing readout
can already resolve a sink. The criterion is exact and qualitative.
A tiny nonzero signal can remove a measurement from the least set.

\section{What survives small errors?}

For two models with different graphs, comparing a row at its original
influence can be delicate. During a sequence of replacements the
relevant downstream tables can change. Write
\[
 t_j(M,N;x)=\tv\bigl(M_j(\cdot\mid x),N_j(\cdot\mid x)\bigr).
\]

\begin{theorem}[Stability and preservation of arrows]\label{thm:stable}
Suppose $\dd(M,N)\le\eta$.
\begin{enumerate}[label=(\alph*)]
\item Replace each table once, in any order listing effects before causes
in $M$. If $K$ is the model just before replacing $j$ and $L$ is the
one just after, then
\begin{equation}\label{eq:hybrid}
 \I_K(j,x)\, t_j(K,L;x)\le 2\eta
 \qquad\text{for every state }x .
\end{equation}
\item If no parent of $j$ in $N$ is reachable from $j$ in $M$, then
\begin{equation}\label{eq:direct}
 \I_M(j,x)\,t_j(M,N;x)\le 2\eta
 \qquad\text{for every state }x .
\end{equation}
\item Suppose every arrow $i\to j$ of $M$ has a witness
$y=x^{i:a}$ with $\I_M(j,x),\I_M(j,y)>0$ and
\begin{equation}\label{eq:edge}
 \tv\bigl(M_j(\cdot\mid x),M_j(\cdot\mid y)\bigr)>
 \frac{2\eta}{\I_M(j,x)}+\frac{2\eta}{\I_M(j,y)}.
\end{equation}
Then $N$ contains every arrow of $M$ and~\eqref{eq:direct} holds for
all $j$.
\end{enumerate}
\end{theorem}

The binary chordless-path argument of the Seinari group
\cite[Lemma 3.2]{ss24} bounds row error by $4\eta$ divided by a path
coefficient, with a lower bound needed only in one model. Its propagation does not add an error at
each edge. Theorem~\ref{thm:stable} uses the best experiment available
in a situation and permits incompatible causal orders. It replaces the
numerator by $2\eta$. In~\eqref{eq:hybrid} the row distance is exactly
$t_j(M,N;x)$, since each table changes just once. Only the influence
depends on the intermediate model. Nothing here guarantees a large denominator.
Influence can decay rapidly with depth.

\begin{proof}
For (a), Lemma~\ref{lem:hybrid} gives $\dd(M,K)\le\eta$ and
$\dd(M,L)\le\eta$. Hence $\dd(K,L)\le2\eta$ and
Lemma~\ref{lem:table} applies.

For (b), fix $U=U_M(j)$ at $u=x_U$, and choose a readout and maps
outside $U\cup\{j\}$. Write
\[
 F(b)=\E_M^{s;\,U=u,\,j=b}h,\qquad
 F'(b)=\E_N^{s;\,U=u,\,j=b}h.
\]
Thus $|F(b)-F'(b)|\le\eta$ for each $b$. Both sets of parents of $j$
are fixed. Consequently with $p=M_j(\cdot\mid x)$, $q=N_j(\cdot\mid x)$
and any map $f$ at $j$,
\[
 \left|\sum_a \bigl(p(a)F(f(a))-q(a)F'(f(a))\bigr)\right|\le\eta.
\]
This uses only the product law~\eqref{eq:law}. After forcing $U$, the
row of $j$ is constant in either model and can be drawn first, even
when $U$ is not ancestral in $N$. Replacing $F'$ by $F$ costs at most
another $\eta$. Choose $F$ attaining the influence and map the positive
and negative parts of $p-q$ to extrema of $F$ as in
Lemma~\ref{lem:table}. This gives~\eqref{eq:direct}.

For (c), proceed in reverse topological order of $M$. On reaching $j$,
all original arrows into its strict descendants have already been
shown to persist. Thus $j$ still reaches each of them in $N$, and none
can be a parent of $j$ there. Apply (b). If an original arrow $i\to j$
were absent, $N_j$ would have the same row at the two states of its
witness. Two applications of~\eqref{eq:direct} and the triangle
inequality would contradict~\eqref{eq:edge}.
\end{proof}

\begin{proposition}[Sharp factor]\label{prop:sharp}
For every $\kappa<2$ there are two models on two binary variables,
a family of readouts and an $\eta>0$ with $\dd(M,N)\le\eta$ for which
no order of single replacements satisfies~\eqref{eq:hybrid} with
$\kappa$ in place of $2$.
\end{proposition}
\begin{proof}
Use the same graph $X\to Y$ for both models and the single readout
$h=2Y-1$. Choose $0<r<1$ with $2r>\kappa$, and put $t=(1-r)/8$.
Use the following probabilities.
\[
\begin{array}{c@{\qquad}ccc}
\toprule
 &P(X=1)&P(Y=1\mid X=0)&P(Y=1\mid X=1)\\
\midrule
 M &r & 1/4-t & 3/4+t \\
 N &r+4rt & 1/4 & 3/4\\
\bottomrule
\end{array}
\]
These are valid since $r+4rt=r+r(1-r)/2<1$. Before remapping $Y$,
the difference $P_M(Y=1)-P_N(Y=1)$ is $-t$ for the identity on $X$
and $t$ for its complement. The two constant maps give $-t,t$ as
well. Remapping $Y$ preserves the absolute difference or makes it
zero. Hence $\dd(M,N)=2t$, which we take for $\eta$. The influence of $X$ is $1+4t$ with $M$'s
second table and $1$ with $N$'s. At the step changing $X$, its row
moves by $4rt=2r\eta$. The product in~\eqref{eq:hybrid} therefore
exceeds $\kappa\eta$ in either order.
\end{proof}

\section{From choices to experimental means}\label{sec:choices}

The observations so far have been numerical means. An optimal binary
choice reports only a sign. To recover magnitudes we now allow the
experimenter to mix profiles before the decision. The resulting
switching argument comes from Richens and Everitt \cite[Appendix C]{re}.
It is related to the utility and probability calibration by objective
lotteries in Anscombe and Aumann \cite[\S 2]{aa}.

\paragraph{Tasks.}
Fix a set $O\subseteq J$ of potentially observed variables. A task
$T=(\lambda,V)$ specifies a distribution $\lambda$ over map profiles
and a set $V\subseteq O$ to display. The agent knows $T$, and before
acting learns the record $v=x_V$. The gain from acting instead of
abstaining is $g(x)$. A policy specifies a probability $\pi_T(v)$
of acting for every task and record. Define
\[
 \gain(g,O)=\{x\mapsto g(x)\ind_{\{x_V=v\}}: V\subseteq O,\,
                      v\in\textstyle\prod_{i\in V}A_i\},\qquad
 G_M^T(v)=\sum_s\lambda(s)\E_M^s[g(x)\ind_{\{x_V=v\}}].
\]
The convention $V=\varnothing$ gives just one record. The largest
expected loss from using $\pi$ instead of an optimal policy is
\begin{equation}\label{eq:regret}
 R_{M,g}(\pi)=\sup_T\sum_v
 \left(\max\{G_M^T(v),0\}-\pi_T(v)G_M^T(v)\right).
\end{equation}
Every summand is nonnegative. The criterion measures regret before
the record is drawn. An impossible record contributes zero for any action.

We say the choice is \emph{unsettled} if each assignment to $O$ extends
both to a state where $g>0$ and to a state where $g<0$. It is unsettled
\emph{by $m>0$} when these states can be chosen with $g\ge m$ and
$g\le-m$ respectively. Each partial record on $V$ then has such
extensions as well. These are conditions on the gain and the state
space. The original law need never produce the extensions.

\begin{theorem}[Optimal and low-regret choices]\label{thm:choices}
Suppose the choice is unsettled. There exists a policy optimal for both
$M$ and $N$ in every task if and only if $d_{\gain(g,O)}(M,N)=0$.
When the distance vanishes, every policy has the same regret in both
models. Thus for an observed optimal policy the entire set of compatible
models is the set described by Theorem~\ref{thm:edits}.

Suppose further that $|g|\le1$, the choice is unsettled by $m>0$,
and one policy has regret at most $\delta$ under both models. Then
\begin{equation}\label{eq:reg-bound}
 d_{\gain(g,O)}(M,N)\le 4(1+1/m)\delta .
\end{equation}
In particular the numerator $2\eta$ in Theorem~\ref{thm:stable}
can be taken to be $8(1+1/m)\delta$.
\end{theorem}

On the binary margin class, MAIS-A2 \cite[Proposition 3.2]{agenda}
recovers the behavioral transform, here the gains $G_M^T(v)$, from
optimal deterministic policies.
For arbitrary binary tables the Seinari group \cite[Theorem 1]{ss23}
proves the equivalence under (M3) alone, which says that the choice
is unsettled. A common stochastic policy optimal on all rational
mixtures already suffices. The report for Dupuy \cite[Proposition 3]{ds23}
gives the bound $4(1+1/\lambda)\delta$ on the binary margin class.
See also \cite{ss27,ds27} on shared regret.
Here the variables can have arbitrary finite alphabets. The bound
needs the gain margin $m$ only at two extensions of each full record,
one of each sign, and applies directly to the table replacements in
Theorem~\ref{thm:stable}.

\begin{proof}
If the means agree, every $G_M^T(v)$ equals its counterpart. Hence
all regrets agree, and a common optimizer can act exactly when this
number is positive.

For the converse and the bound, take any pure profile and record,
with unnormalized gains $\xi,\xi'$ under the two models. Put
$\mu=(\xi+\xi')/2$. Choose a state extending the record with gain
opposite in sign to $\mu$ and of magnitude $w>0$, using either
sign if $\mu=0$. Mix the pure profile with the profile setting all
variables to this state. Give the latter weight
$p=|\mu|/(w+|\mu|)$ and display the same $V$. The two gains on
the record become
\[
 (1-p)(\xi-\xi')/2,\qquad (1-p)(\xi'-\xi)/2 .
\]
If their common magnitude is $b$, a single action probability $q$
costs $qb$ in one model and $(1-q)b$ in the other. Both costs are
at most $\delta$ by~\eqref{eq:regret}. Therefore
\[
 |\xi-\xi'|\le 4\delta/(1-p)=4\delta(1+|\mu|/w).
\]
For $\delta=0$ this proves equality without a boundedness assumption.
For the quantitative assertion, $|\mu|\le1$ and we can take $w\ge m$.
\end{proof}

\begin{example}[Changing the stakes]\label{ex:reveal}
Keep the two keys and $O=\varnothing$, but charge different amounts
for the three failure modes. In the order $00,01,10,11$, take gains
$(-1,-3,-2,2)$. At every state each coordinate can change this
readout. Theorems~\ref{thm:measure} and~\ref{thm:choices} imply
identification of \emph{every} two-bit model from optimal choices.

For an explicit check, mix a profile that disables one key and leaves
the other alone with the profile that supplies both keys. If the first
profile has expected loss $\ell$, indifference occurs at weight
$\ell/(2+\ell)$ on the sure success. The weights are
\[
\begin{array}{lccc}
\toprule
 & A&B&C\\
\midrule
 X\text{ disabled}& 7/12 & 1/2 & 1/2\\
 Y\text{ disabled}& 3/7 & 3/7 & 11/31\\
\bottomrule
\end{array}
\]
For instance, disabling $X$ costs $1+2(9/10)$ on average in $A$,
while disabling $Y$ costs $1+1/10$ in $C$. The two thresholds
separate the three models without any assumption on how ties are
resolved.
\end{example}

\section{When the gain is unknown}

The policy can convey information about both its objective and its
model because a fully specified intervention fixes the outcome
independently of the model. Only gain differences enter the comparison
between acting and abstaining. Multiplying every gain by the same
positive constant preserves optimality. Moreover, if $g$ is everywhere
nonnegative then always acting is optimal under every model. If it is
everywhere nonpositive then always abstaining is optimal. These cases
explain the role of two-sided variation in the following result.

This observation has precedents in inverse reinforcement learning.
Ng and Russell \cite{ng} characterized compatible rewards for known
dynamics, and Amin and Singh \cite[Theorems 3--4]{amin} studied
identification by varying environments. The planner assumption matters
\cite{armstrong}. Here we fix binary expected-gain maximization,
allow uniform regret, and quantify how closely two unknown gains must
agree after one change of scale. When both candidate gains are
unsettled, hiding the gain leaves the identified set of causal models
unchanged under exact optimality. With bounded regret, the calibration
error enters the comparison through the transferred regret $\delta_*$.

\Needspace{12\baselineskip}
\begin{theorem}[Calibration by a common policy]\label{thm:unknown}
Let $g,g'$ be unsettled for the same $O$. There exists a common
optimal policy for $(M,g)$ and $(N,g')$ if and only if, for some
$c>0$,
\[
 g=cg',\qquad d_{\gain(g,O)}(M,N)=0.
\]

Suppose $|g|,|g'|\le1$, both gains are unsettled by $0<m\le1$,
and a policy has regret at most $0\le\delta<m/2$ in both problems.
Set
\[
 C=\frac{1+2\delta}{m-2\delta},\qquad
 e=(1+1/m)(1+\sqrt C)^2\delta .
\]
There exists $c\in[1/C,C]$ with $\|g-cg'\|_\infty\le e$. The same
policy has regret at most $\delta_*=\max\{\delta,c\delta+e\}$ for
both $(M,g)$ and $(N,g)$. In particular,
$d_{\gain(g,O)}(M,N)\le 4(1+1/m)\delta_*$.
\end{theorem}

\begin{proof}
First prove the quantitative assertion. With no record displayed,
let $K$ be the set of pairs of expected gains $(a,b)$ under $(M,g)$
and $(N,g')$ for the same task. This is a compact convex subset of
$[-1,1]^2$ since the experimenter can choose any distribution on the
finite set of profiles. It contains $(g(x),g'(x))$ for every state.
Each coordinate thus takes a value at least $m$ and another at most
$-m$.

The set $K$ is disjoint from the open convex region
\[
 W=\{(a,b):a>0>b,\ \delta/a+\delta/(-b)<1\}.
\]
Indeed, acting with probability $q$ at a point with $a>0>b$ requires
$1-q\le\delta/a$ and $q\le\delta/(-b)$. By the same argument
$K$ misses $-W$. Convexity of $W$ follows from convexity of the
reciprocal on the positive half-line.

Separate $K$ from $W$ by a nonzero functional $ua-vb$, with
$\sup_K(ua-vb)\le\inf_W(ua-vb)$. Translating $W$ to the right or
down gives $u,v\ge0$. If $u=0$, the right side is $v\delta$,
as $-b$ can approach $\delta$ from above while $a$ grows arbitrarily
large. The left side is at least $vm$, a contradiction. Similarly
$v>0$. Put $c_1=v/u$. The point
\[
 \bigl(\delta(1+\sqrt{c_1}),-\delta(1+1/\sqrt{c_1})\bigr)
\]
is in the closure of $W$, including at $\delta=0$. Using this point
and repeating the separation for $-W$ yields $c_1,c_2>0$ such that,
throughout $K$,
\begin{equation}\label{eq:sep}
 a-c_1b\le(1+\sqrt{c_1})^2\delta,\qquad
 c_2b-a\le(1+\sqrt{c_2})^2\delta.
\end{equation}
Use $(1+\sqrt c)^2\le 2(1+c)$ in the first inequality. A point with
$b\le-m$ gives $-1+c_1m\le2(1+c_1)\delta$. A point with $a\ge m$
gives $m-c_1\le2(1+c_1)\delta$. These imply $1/C\le c_1\le C$.
Using $b\ge m$ and $a\le-m$ in the second inequality gives the same
bounds on $c_2$.

Let $L=(1+\sqrt C)^2\delta$. Adding~\eqref{eq:sep} gives
$(c_2-c_1)b\le 2L$. The available signs of $b$ imply
$|c_2-c_1|\le 2L/m$. For $c=(c_1+c_2)/2$ we obtain
$|a-cb|\le L+L/m=e$ everywhere on $K$, in particular on the
deterministic pairs.

The policy's regret under $(N,cg')$ is at most $c\delta$. In
\eqref{eq:regret}, the function $z\mapsto\max(z,0)-qz$ is
$1$-Lipschitz for $q\in[0,1]$. Replacing $cg'$ by $g$ changes each
record's summand by at most $e$ times the probability of that record.
The sum changes by at most $e$. Apply Theorem~\ref{thm:choices}.

For the exact case, divide both gains by a common positive bound on
their absolute values. A positive common margin then exists by
finiteness and unsettledness. Set $\delta=0$ and undo the normalization.
Conversely, proportional gains and equality of the readout means
give a common optimizer by Theorem~\ref{thm:choices}.
\end{proof}

\Needspace{13\baselineskip}
\section{Logit choices and record probabilities}

Suppose the data give action probabilities under a specified response
law. Write $\sg(z)=(1+\exp(-z))^{-1}$ and take a positive inverse
temperature $\beta$. Given task $T$ and record $v$, the action
probability is
\[
 \pi_T(v)=\sg\left(\beta\frac{G_M^T(v)}{p_M^T(v)}\right),
 \qquad p_M^T(v)=P_M^T(x_V=v),
\]
where $P_M^T=\sum_s\lambda(s)P_M^s$. Define the probability to
be $1/2$ at an impossible record. This is a binary conditional
logit model \cite{mcfadden}. Related behavioral models in reward
inference include the Boltzmann likelihood in Ramachandran and
Amir \cite{ramachandran} and the identifiability framework of
Skalse et al.\ \cite{skalse}. All bounds below concern deterministic
errors in probabilities, with no assumption about how many actions
were sampled to estimate them.

\paragraph{A comparison convention.}
Compare $(M,g,\beta)$ and $(N,g',\beta')$ with $\beta,\beta'>0$.
For quantitative claims assume $|g|,|g'|\le1$ and $\beta,\beta'\le B$.
If the two probabilities on a given test differ by at most $\eps$,
the corresponding arguments of $\sg$ differ by at most
\[
 \gamma=4\cosh^2(B/2)\eps .
\]
Indeed $\sg'(z)=1/(4\cosh^2(z/2))$ for $|z|\le B$. Write
$e_\beta=\gamma/\beta$. For an exact comparison the function
$\sg$ is injective without any bounds on payoffs or temperatures.

\begin{proposition}[No observations]\label{prop:pure}
For $O=\varnothing$, agreement of all pure-profile action probabilities
is equivalent to $\beta g=\beta'g'$ and $d_{\{g\}}(M,N)=0$.
These conditions imply agreement on all mixtures. If $g'=g\ne0$,
the inverse temperatures are equal.

Under the comparison bounds, probability discrepancies at most $\eps$
on pure profiles imply
\[
 \|g-(\beta'/\beta)g'\|_\infty\le e_\beta,\qquad
 d_{\{g\}}(M,N)\le 2e_\beta .
\]
For common $g,\beta$ the last bound improves to $e_\beta$.
\end{proposition}
\begin{proof}
Fully specified states give the logits $\beta g(x),\beta'g'(x)$.
Hence they calibrate the scaled gain with the asserted error. For
an arbitrary pure profile the same logit bound controls
$|\E_M^s g-\E_N^s[(\beta'/\beta)g']|$ by $e_\beta$. Replacing the
second gain by $g$ costs at most another $e_\beta$, or zero for
common parameters. The argument with equality uses injectivity
directly. Conversely, matching scaled gains and means gives matching
logits for all mixtures by linearity.
\end{proof}

For the original two keys, even knowing the exact action probabilities
at every positive inverse temperature would leave the three models
indistinguishable. Br\v{c}i\'c \cite[issue 24]{brcic} gives this
transfer of the earlier collision to Boltzmann behavior.

\begin{example}[Why a record can hide its own probability]\label{ex:logit}
Let $X,Y$ be independent bits in each model, with
$P_M(X=1)=1/4$, $P_N(X=1)=3/4$ and
$P_M(Y=1)=P_N(Y=1)=3/4$. Let $O=\{X\}$ and $g=2Y-1$.
In a pure experiment, remapping the two bits separately preserves
independence. Both models have the same possible records and the same
conditional gains there. All pure action probabilities coincide for
common $\beta$, even if the record is sometimes hidden. Yet with
the identity maps the readout $g\ind_{\{X=1\}}$ has means $1/8$ and
$3/8$. The MAIS-O29 report prepared for Dupuy gives this independence
obstruction \cite[Proposition 6.6]{ds29}.
\end{example}

\Needspace{9\baselineskip}
\subsection{Two mixtures per completed record}

Augment the record gains by the record probabilities, giving the
readouts $\gain_+(g,O)=\gain(g,O)\cup\gain(1,O)$. For each assignment
to $O$, assume there are two states $z_1,z_2$ extending it with
$g(z_1)-g(z_2)\ge\Delta>0$. Call these states \emph{anchors}.
Unsettledness by $m$ suffices with $\Delta=2m$. Fix one anchor pair for every full assignment to $O$. For a record on
$V\subseteq O$ use the pair associated with a completion to $O$.

For a pure profile $s$, a record $v$ and each such completion, mix $s$ in equal proportions
with the constant profile setting the state to $z_i$. Display $V$
and read the action probability on $v$. Do this for $i=1,2$.
The equal-weight construction and the known-parameter inversion
come from the same report \cite[Proposition 2.1]{ds29}. We include them to give the full
comparison when the parameters are unknown.
The exact no-record calibration tests in Proposition~\ref{prop:pure}
can be used to order the states within each record by $\beta g$,
which gives the same ordering as $g$.

\begin{theorem}[Two anchors]\label{thm:anchors}
Under the anchor assumption, agreement on the deterministic state
tests with no record and the two mixture tests for every $s,V,v$ and completion
is equivalent to
\begin{equation}\label{eq:augmented}
 \beta g=\beta'g',\qquad d_{\gain_+(g,O)}(M,N)=0.
\end{equation}
These conditions imply equality of record probabilities and action
probabilities on every mixed task.

Under the comparison bounds, if probabilities differ by at most $\eps$
on the specified tests, then
\[
 \|g-(\beta'/\beta)g'\|_\infty\le e_\beta,\qquad
 d_{\gain_+(g,O)}(M,N)\le 16 e_\beta/\Delta .
\]
For common $g,\beta$, the two mixture tests alone give
$d_{\gain_+(g,O)}(M,N)\le8e_\beta/\Delta$.
\end{theorem}

\begin{proof}
Fix a profile and record. Let $p,p'$ be their two probabilities of
the record, and $G,G'$ the means of $g$ times its indicator under
$M,N$, respectively. We use $g$ on \emph{both} sides for these
means. Write $a_i=g(z_i)$. The corresponding conditional means
on the mixtures, still calculated with $g$, are
\begin{equation}\label{eq:anchor-formula}
 u_i=\frac{G+a_i}{1+p},\qquad
 u'_i=\frac{G'+a_i}{1+p'}.
\end{equation}
The mixtures give the record probability at least $1/2$ in both
models, even when $p$ or $p'$ vanishes.

Under exact agreement the deterministic tests give $\beta g=\beta'g'$.
Injectivity of $\sg$ therefore gives $u_i=u'_i$. Subtracting the
two anchor equations gives
\[
 u_1-u_2=\frac{a_1-a_2}{1+p}\ne0.
\]
This determines $p$, and either equation then determines $G$. Thus
$p=p'$ and $G=G'$. Conversely, \eqref{eq:augmented} gives the two
equalities on any mixture by linearity. The logits agree whenever
the record is possible, and at an impossible record the conventions
agree too.

For the quantitative claim, the deterministic tests again give
$\|g-(\beta'/\beta)g'\|_\infty\le e_\beta$. After dividing both
logits by $\beta$, using $g$ for $N$ costs at most $e_\beta$ in
conditional mean. Hence $|u_i-u'_i|\le \tau$, where $\tau=2e_\beta$
in general and $\tau=e_\beta$ for common parameters. In that latter
case the deterministic tests were unnecessary. Put
\[
 r_i=(G-G')-u_i(p-p')=(1+p')(u_i-u'_i).
\]
Now $|r_i|\le2\tau$, $|u_i|\le1$ and $u_1-u_2\ge\Delta/2$.
Solving the two linear equations gives
\[
 p-p'=\frac{r_2-r_1}{u_1-u_2},\qquad
 G-G'=\frac{u_1r_2-u_2r_1}{u_1-u_2}.
\]
Each absolute value is at most $8\tau/\Delta$.
\end{proof}

Apply Theorem~\ref{thm:stable} with $\HH=\gain_+(g,O)$. The bounds
assume the chosen anchors have the stated spread. Selecting them from
noisy data is a separate statistical problem.

\Needspace{11\baselineskip}
\begin{corollary}[Which records identify the model?]\label{cor:records}
For a fixed $g$, the augmented means $\gain_+(g,O)$ identify $M$ among
all acyclic models if and only if $B_M(\{g\})\subseteq O$.
Under the anchor assumption the same test applies to the logit
experiments with unknown $g$ and $\beta$.
\end{corollary}
\begin{proof}
All coordinates in $O$ are directly detectable in every state through
their record indicators. Outside $O$ the indicators stay fixed, so
sensitivity to a coordinate is exactly that of $g$ alone, included
via the empty record. Apply Theorem~\ref{thm:measure}(a). For the
logit claim use Theorem~\ref{thm:anchors}. If the condition fails,
the equivalent competing model can use the very same $g,\beta$.
\end{proof}

Showing more variables to the agent may destroy the anchor assumption.
For instance, if $O=J$, each full record has only one extension.
The design conclusion for external marginal measurements in
Theorem~\ref{thm:measure} has no such restriction.

\section{Scope of the results}

The result identifies conditional laws attributed to an agent.
Their internal representation remains undetermined.
Ceriscioli and Mohan \cite[Theorems 2--3]{cm} analyze a different
difficulty when the decision itself changes subsequent variables.
Predicting a response under distribution shift \cite{bellot} and
recovering dynamics by varying goals \cite{rabe} also ask different
questions of an agent.

There is a parallel tradition of eliciting subjective causal structure
from preferences. Schenone \cite{sch} studies a decision-theoretic
foundation for causal beliefs. Ellis and Thysen \cite[Theorem 1]{et}
characterize the graphs rationalizing stochastic choices in their
model. Halpern and Piermont \cite[Theorems 1--2]{hp} analyze when
preferences over interventions identify deterministic causal equations.
The data here are restricted to one binary decision but require a
rich family of interventions, with arbitrary maps at every variable.

Finally, the binary margin questions in \cite{agenda} involve
additional restrictions; collisions, revised margin conditions
\cite{novikov,brcic,ds23,ss23,ss24}, and statistical designs for
Boltzmann agents \cite{ds29,ss29} have been studied in that setting. The present criteria concern a
specified model, with every acyclic alternative on the same alphabets
allowed. If an application excludes graphs or rows by prior knowledge,
a competing model constructed here may be inadmissible. The stability
bounds control the inverse problem given uniform errors in experiments.
They do not bound the effort of collecting those experiments.

\paragraph{Formal scope.}
The Lean~4 development allows arbitrary sets of readouts, expressing
positive influence by a witnessing difference. It includes the
equivalence, reversal and path results, both minimum measurement sets,
the criterion for augmented means, stability and sharpness, and the
optimal, low-regret and logit comparisons. It also includes the
two-key and pure-profile examples.

\paragraph{Use of AI.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed proofs,
Lean~4 formalizations, measurement criteria, checks, prior-work
review, statement audits against Lean, and exposition under the
author's direction.

\begingroup
\small
\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{amin}
K.~Amin and S.~Singh.
\href{https://arxiv.org/abs/1601.06569}{Towards resolving unidentifiability in inverse reinforcement learning}.
arXiv:1601.06569, 2016.

\bibitem{acw}
D.~Angluin, J.~Aspnes, J.~Chen and Y.~Wu.
\href{https://doi.org/10.1016/j.jcss.2008.07.004}{Learning a circuit by injecting values}.
\emph{Journal of Computer and System Sciences} 75(1), 60--77, 2009.

\bibitem{acer}
D.~Angluin, J.~Aspnes, J.~Chen, D.~Eisenstat and L.~Reyzin.
\href{https://jmlr.org/papers/volume10/angluin09a/angluin09a.pdf}{Learning acyclic probabilistic circuits using test paths}.
\emph{Journal of Machine Learning Research} 10, 1881--1911, 2009.

\bibitem{aa}
F.~J.~Anscombe and R.~J.~Aumann.
\href{https://doi.org/10.1214/aoms/1177704255}{A definition of subjective probability}.
\emph{Annals of Mathematical Statistics} 34(1), 199--205, 1963.

\bibitem{armstrong}
S.~Armstrong and S.~Mindermann.
\href{https://proceedings.neurips.cc/paper/2018/hash/d89a66c7c80a29b1bdbab0f2a1a94af8-Abstract.html}{Occam's razor is insufficient to infer the preferences of irrational agents}.
\emph{Advances in Neural Information Processing Systems} 31, 2018.

\bibitem{bellot}
A.~Bellot, J.~Richens and T.~Everitt.
\href{https://arxiv.org/abs/2506.02923}{The limits of predicting agents from behaviour}.
arXiv:2506.02923, 2025.

\bibitem{brcic}
M.~Br\v{c}i\'c.
\href{https://github.com/mbrcic/ai-safety-formalization-atlas}{AI Safety Formalization Atlas}.
See also the public Math for AI Safety notes on
\href{https://github.com/Math-for-AI-Safety/MAIS/issues/24}{noninjectivity of Boltzmann behavior}
and \href{https://github.com/Math-for-AI-Safety/MAIS/issues/31}{incompatible margin conditions},
issues 24 and 31, 2026.

\bibitem{cm}
M.~Ceriscioli and K.~Mohan.
\href{https://papers.nips.cc/paper_files/paper/2025/file/6fe10a4c0d680609f0560920bd9ade4a-Paper-Conference.pdf}{Agents robust to distribution shifts learn causal world models even under mediation}.
\emph{Advances in Neural Information Processing Systems} 38, 2025.

\bibitem{ds23}
Report prepared for T.~Dupuy.
\href{https://github.com/tdupu/maisi-verified/blob/95084857a88f0b6b5aab9a475555acbb1c0f1bbf/dumps/2026-12-19-mais-o23-do-margins-imply-behavioral-identifiability-o/report.md}{Do margins imply behavioral identifiability of causal models?}
Math for AI Safety, MAIS-O23, 2026.

\bibitem{ds27}
Report prepared for T.~Dupuy.
\href{https://github.com/tdupu/maisi-verified/blob/95084857a88f0b6b5aab9a475555acbb1c0f1bbf/dumps/2026-12-19-mais-o27-how-agent-regret-limits-causal-model-identifi/report.md}{How agent regret limits causal model identifiability}.
Math for AI Safety, MAIS-O27, 2026.
See also \href{https://github.com/Math-for-AI-Safety/MAIS/issues/98}{issue 98}.

\bibitem{ds29}
Report prepared for T.~Dupuy.
\href{https://github.com/tdupu/maisi-verified/blob/95084857a88f0b6b5aab9a475555acbb1c0f1bbf/dumps/2026-12-19-mais-o29-estimation-rates-and-query-design-for-boltzma/report.md}{Estimation rates and query design for Boltzmann agents}.
Math for AI Safety, MAIS-O29, 2026.

\bibitem{et}
A.~Ellis and H.~C.~Thysen.
\href{https://arxiv.org/abs/2106.05957v4}{Subjective causality in choice}.
arXiv:2106.05957v4, 2025.

\bibitem{everitt21}
T.~Everitt, R.~Carey, E.~D.~Langlois, P.~A.~Ortega and S.~Legg.
\href{https://doi.org/10.1609/aaai.v35i13.17368}{Agent incentives: a causal perspective}.
\emph{Proceedings of the AAAI Conference on Artificial Intelligence} 35(13), 11487--11495, 2021.

\bibitem{hp}
J.~Y.~Halpern and E.~Piermont.
\href{https://arxiv.org/abs/2401.10937}{Subjective causality}.
arXiv:2401.10937, 2024.

\bibitem{hgb}
J.~M.~Hendrickx, M.~Gevers and A.~S.~Bazanella.
\href{https://arxiv.org/abs/1803.05885}{Identifiability of dynamical networks with partial node measurements}.
arXiv:1803.05885, 2018.

\bibitem{levine}
L.~Levine.
\href{https://arxiv.org/abs/2609.15289}{Math for AI safety: an invitation for mathematicians}.
arXiv:2609.15289, 2026.

\bibitem{agenda}
Math for AI Safety.
\href{https://github.com/Math-for-AI-Safety/MAIS/blob/f5f8b929714a117397be5d38b2777107733b8e3f/agendas/A2/MAIS-A2.tex}{Recovering world-models from behavior: finite-sample identifiability of causal models}.
Research agenda A2, draft of July 12, 2026, especially Proposition 3.2
and Questions and Problems 4.1, 4.2, 4.6, 4.8 and 5.2.

\bibitem{mcfadden}
D.~McFadden.
\href{https://escholarship.org/uc/item/0p99072q}{Conditional logit analysis of qualitative choice behavior}.
In P.~Zarembka (ed.), \emph{Frontiers in Econometrics}, 105--142.
Academic Press, 1974.

\bibitem{ng}
A.~Y.~Ng and S.~Russell.
\href{https://ai.stanford.edu/~ang/papers/icml00-irl.pdf}{Algorithms for inverse reinforcement learning}.
\emph{Proceedings of the 17th International Conference on Machine Learning},
663--670, 2000.

\bibitem{novikov}
S.~Novikov.
\href{https://github.com/Math-for-AI-Safety/MAIS/issues/6}{Three-graph behavioral collision}
and \href{https://github.com/Math-for-AI-Safety/MAIS/issues/7}{incompatibility of proposed margin conditions}.
Math for AI Safety issues 6 and 7, 2026.

\bibitem{pearl}
J.~Pearl.
\emph{Causality: Models, Reasoning, and Inference}, 2nd edition.
Cambridge University Press, 2009.

\bibitem{ramachandran}
D.~Ramachandran and E.~Amir.
\href{https://ijcai.org/proceedings/2007/0416.pdf}{Bayesian inverse reinforcement learning}.
\emph{Proceedings of the 20th International Joint Conference on Artificial Intelligence},
2586--2591, 2007.

\bibitem{rabe}
J.~Richens, D.~Abel, A.~Bellot and T.~Everitt.
\href{https://arxiv.org/abs/2506.01622v5}{General agents contain world models}.
arXiv:2506.01622v5, 2025.

\bibitem{re}
J.~Richens and T.~Everitt.
\href{https://arxiv.org/abs/2402.10877}{Robust agents learn causal world models}.
\emph{International Conference on Learning Representations}, 2024.

\bibitem{sch}
P.~Schenone.
\href{https://arxiv.org/abs/1812.07414v6}{Causality: a decision-theoretic foundation}.
arXiv:1812.07414v6, 2024.

\bibitem{ss23}
Seinari Research Group (Talya and Sara).
\href{https://github.com/seinari-ai/mais-lean/blob/5ac7be196ecbc558ec1e531413f0b2d9d0c53a40/solutions/MAIS-O23/PROOF_NOTE.md}{Exact characterization of behavioral identifiability on margin classes}.
Math for AI Safety, MAIS-O23, 2026. See also
\href{https://github.com/Math-for-AI-Safety/MAIS/pull/105}{pull request 105}.

\bibitem{ss24}
Seinari Research Group (Talya and Sara).
\href{https://github.com/seinari-ai/mais-lean/blob/5ac7be196ecbc558ec1e531413f0b2d9d0c53a40/solutions/MAIS-O24/PROOF_NOTE.md}{Exact shape dichotomy, explicit linear margins, and depth lower bounds for causal identifiability}.
Math for AI Safety, MAIS-O24, 2026.

\bibitem{ss27}
Seinari Research Group (Talya and Sara).
\href{https://github.com/seinari-ai/mais-lean/blob/5ac7be196ecbc558ec1e531413f0b2d9d0c53a40/solutions/MAIS-O27/PROOF_NOTE.md}{Exact regret floor, linear asymptotics, and graph identifiability threshold}.
Math for AI Safety, MAIS-O27, 2026.

\bibitem{ss29}
Seinari Research Group (Talya and Sara).
\href{https://github.com/seinari-ai/mais-lean/blob/5ac7be196ecbc558ec1e531413f0b2d9d0c53a40/solutions/MAIS-O29/PROOF_NOTE.md}{The bits spent finding a switching surface}.
Math for AI Safety, MAIS-O29, 2026.

\bibitem{ss34}
Seinari Research Group (Talya and Sara).
\href{https://github.com/seinari-ai/mais-lean/blob/5ac7be196ecbc558ec1e531413f0b2d9d0c53a40/solutions/MAIS-O34/PROOF_NOTE.md}{Exact identified set for two-variable causal models}.
Math for AI Safety, MAIS-O34, 2026.

\bibitem{skalse}
J.~M.~V.~Skalse, M.~Farrugia-Roberts, S.~Russell, A.~Abate and A.~Gleave.
\href{https://proceedings.mlr.press/v202/skalse23a}{Invariance in policy optimisation and partial identifiability in reward learning}.
\emph{Proceedings of Machine Learning Research} 202, 32033--32058, 2023.

\bibitem{sneiderman}
R.~Sneiderman.
\href{https://github.com/Math-for-AI-Safety/MAIS/issues/4}{Exact fibers, regret geometry, and a single graph-threshold program}.
Math for AI Safety issue 4, 2026.

\bibitem{vh}
R.~Vizuete and J.~M.~Hendrickx.
\href{https://arxiv.org/abs/2405.07636v3}{Nonlinear network identifiability with full excitations}.
arXiv:2405.07636v3, 2026.

\end{thebibliography}
\end{document}